\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}

\newtheorem{example}[thm]{Example}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}

\newcommand{\Hg}{\operatorname{Hg}}

\newcommand{\End}{\operatorname{End}}

\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\TC}{\mathrm{TC}}
\hypersetup{pdftitle={Independent specialization of simple factors and products of exceptional motives},pdfauthor={Santiago Pineda Montoya}}
\title[Independent specialization of simple factors]{Independent specialization of simple factors and products of exceptional motives}
\begin{document}
\begin{abstract}
We give a specialization criterion for several simple cohomological factors sampled along rational functions of integral linear forms. Repetitions of the same type and an arbitrary fixed auxiliary variety are allowed. The Hodge argument counts adjoint coincidences. The arithmetic argument combines one finite Hilbert quotient with independence of the rank and a principal subgroup test. Under the stated geometric and specialization hypotheses we obtain
rational Hodge and generalized Hodge transfer for the projected
$G_2$ and $E_8$ families. Rational Tate transfer holds on one set of
density one for every coefficient prime and finite extension,
assuming Tate for the corresponding auxiliary power over that same
field at that same prime. This last assertion does not require
integer Hodge specialization. Any finite list of distinct nonconstant
rational affine functions is allowed, even in one variable.
We also obtain simultaneous transfer for the invariant middle
summands of odd-dimensional weighted Dwork families sampled by
rational functions with a finite pole, optionally together with the
exceptional factors. In the Dwork case a regular unipotent at a pole
and a rank comparison suffice. The generalized Hodge problem then
requires primitive exterior-power supports. The remaining tests on
powers of the auxiliary reduce to a single bounded power, assuming
semisimplicity on its cohomology in the arithmetic case. We apply
the support argument to products with K3 surfaces of transcendental
ranks five and six.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
A family may have all the predicted algebraic cycles at almost every positive integer and still present a specialization problem on a sparse set such as the squares. Even if individual groups are known, a diagonal between isomorphic simple factors can introduce new tensors on their product. We address both issues for the exceptional local systems of Yun \cite{gtwo:Yun}, with the geometric realizations and individual cycle results of Zheng \cite{gtwo:Zheng}. The independent construction of Severn \cite{gtwo:Severn} concerns the $G_2$ case.

For $D\in\{G_2,E_8\}$ let $X_{D,s}$ and $\pi_{D,s}$ be the
smooth projective fibre and the algebraic projector specified in
Section~\ref{ex:inputs}, at a parameter $s$ in the common open $S$.
Write
\[
 U_{D,s}=\pi_{D,s}H^{d_D}(X_{D,s}),\qquad
 (d_{G_2},d_{E_8})=(6,58),\qquad
 (\dim U_{G_2,s},\dim U_{E_8,s})=(7,248).
\]
Cohomology has coefficients in $\Q$ for Betti realizations and
$\Q_\ell$ for geometric \'etale realizations. On a projected summand of
degree $w$, rational Hodge and rational Tate refer to algebraicity of
classes of type $(0,0)$ and Galois-fixed classes respectively after
twisting by $w/2$ when $w$ is even. There is no such condition for
odd $w$. Generalized Hodge asks for support of each rational
sub-Hodge structure in its Hodge coniveau before twisting. We use
$Y^0=\operatorname{Spec} K$. Write $\TC_{L,\ell}$ for this rational Tate condition over $L$ at $\ell$.
A set $\mathcal D\subset\Z_{>0}^r$ has
box density one if $B^{-r}\#(\mathcal D\cap[1,B]^r)\to1$.

\begin{introtheorem}[Transfer at affine parameters]\label{ex:intro}
Assume the geometric and specialization inputs of
Section~\ref{ex:inputs}. Let $r,k\ge1$ and let
$s_1,\ldots,s_k\in\Q[x_1,\ldots,x_r]$ be pairwise distinct
nonconstant affine functions. Fix a smooth projective $Y$ over the
common number field $K\subset\C$. There is a set $\mathcal D$ of box
density one on which all $s_i(\mathbf n)$ lie in $S$. For each
$\mathbf n\in\mathcal D$ and all integers $b,j,m_{i,D}\ge0$ put
\[
 T_{\mathbf n}(b,j,\mathbf m)=
 H^j(Y^b)\otimes\bigotimes_{i=1}^k\bigotimes_{D\in\{G_2,E_8\}}
                   U_{D,s_i(\mathbf n)}^{\otimes m_{i,D}} .
\]
Let $\mathcal C$ be rational Hodge, generalized Hodge, or rational
Tate over a finite extension $L/K$ at a prime $\ell$. Then
\[
 \mathcal C\big(H^j(Y^b)\big)
 \quad\Longleftrightarrow\quad
 \big[\ \forall\,\mathbf m\ge0,\quad
   \mathcal C\big(T_{\mathbf n}(b,j,\mathbf m)\big)\ \big].
\]
For Tate the same $L$ and $\ell$ occur on the two sides, and
$\mathcal D$ works for all $L$ and $\ell$ simultaneously. The Tate
assertion alone requires only the first two inputs.
\end{introtheorem}
\noindent\hyperref[ex:transferproof]{Proof in Section~\ref*{ex:cycles}.}

Theorem~\ref{gtwo:box} allows nonlinear parameters, for instance $n,n+1,n^2$ together. Theorem~\ref{ex:general} isolates the general specialization mechanism. Its arithmetic part permits a nonreductive auxiliary group. Theorem~\ref{ex:rankcriterion} explains why the mixed assertion can be checked at a single coefficient prime once the individual groups are controlled. Neither the set of good tuples nor the first good integer is made effective.

Zheng's Theorems~A and B provide the individual case. His Corollary~7.2 treats the product with one occurrence of each type, including different individually Hodge-generic parameters on the Hodge side and a common parameter on the arithmetic side. A density-one statement at the integers alone gives no density conclusion along $n^2$. Our aim is to allow multiple occurrences of either type in linked specializations and all powers of a fixed auxiliary, while keeping the individual cycle and support constructions separate. All assertions concern the specified summands.

\subsection*{A symplectic application}
For a positive integer $g$ put $d=2g+1$ and let $W_{g,t}$ be the
invariant part of the middle cohomology of
$\sum_{j=1}^d x_j^d=dt\prod_{j=1}^d x_j$ in $\PP^{d-1}$ under
diagonal $d$-th roots of unity of product one. The following case of
our second construction needs no exceptional-motive input.

\begin{introtheorem}[Simultaneous Tate transfer at reciprocal parameters]\label{ex:introdw}
Let $K$ be any number field, $Y/K$ smooth projective, and
$g_1,\ldots,g_a$ distinct positive integers, $a\ge1$. There is a set
of positive integers $n$ of natural density one such that, for
$t=1+1/n$, all $b,j\ge0$, every finite $L/K$ and every prime $\ell$,
rational Tate surjectivity over $L$ at $\ell$ satisfies
\[
 \TC_{L,\ell}\big(H^j(Y^b)\big)
 \iff
 \left[\ \forall\,\mathbf u\in\Z_{\ge0}^a,\quad
 \TC_{L,\ell}\left(H^j(Y^b)\otimes
                  \bigotimes_{h=1}^{a}W_{g_h,t}^{\otimes u_h}\right)
 \right].
\]
\end{introtheorem}
\noindent\hyperref[ex:dwproof]{Proof in Section~\ref*{ex:dwsec}.}
In this example $v_p(t-1)\le0$ at every prime. The criterion
does not need a second local test at the fibre $1$.
Theorem~\ref{ex:dwork} allows repeated ranks, subject to geometric
separation, and specifies the additional inputs for the Hodge assertions.

\subsection*{Related results}
The specialization of classical symplectic factors in the quintic families is studied in \cite[Theorems~G and I]{Series06}. Local recognition of a product of proposed reductive factors from tensors and inertia is addressed in \cite[Theorem~B]{Series11}. We use the single-block argument of \cite[Lemmas~5.3 and~7.1]{Series11} in its rational-parameter case and the primitive support test of \cite[Theorem~C and Proposition~9.1]{Series09}. The density problem in \cite[Theorem~9.2]{Series09} uses the integer coordinates themselves and a prescribed finite set of coefficient primes. Here a change of sampling supplies the extra local information for all primes at once.

\section{Proof strategy and dependencies}
The invariant tensor test in Proposition~\ref{gtwo:cubic} records the cycle input needed on individual powers. The support input is stronger. The specialization proof uses the integer Hodge theorem of Baldi, Binyamini and Urbanik \cite{gtwo:BBU} and the classical quantitative Hilbert theorem in the form recalled by Zywina \cite{ex:HIT}. The diagram records where each enters.
\begin{figure}[H]\centering
\begin{tikzpicture}
\node[assume] (a) at (0,0) {Full geometric groups and pairwise separation};
\node[outside] (b) at (5,0) {Integer Hodge genericity \cite{gtwo:BBU}};
\node[outside] (c) at (10,0) {Hilbert theorem \cite{ex:HIT}};
\node[inside] (d) at (2.5,-1.7) {Adjoint count and Lemma~\ref{ex:pairs}};
\node[inside] (e) at (8,-1.7) {Lemma~\ref{ex:hit} and Theorem~\ref{ex:rankcriterion}};
\node[assume] (f) at (11,-3.5) {Principal triple\\Proposition~\ref{ex:contacts}};
\node[result] (g) at (5,-3.5) {Theorem~\ref{ex:general}\\joint groups};
\node[assume] (h) at (0,-5.3) {Cycles and supports\\\cite[Theorem~A]{gtwo:Zheng}};
\node[result] (i) at (5,-5.3) {Theorems~\ref{gtwo:box} and~\ref{ex:intro}\\mixed transfer};
\foreach \x/\y in {a/d,b/d,c/e,d/g,e/g,f/g,g/i,h/i} \draw[arr] (\x)--(\y);
\draw[arr] (a.south east) -- ++(.35,-.2) -| (e.north);
\end{tikzpicture}
\figlegend
\end{figure}
In the arithmetic argument Lemma~\ref{ex:hit} controls the mixed
group at one prime. Theorem~\ref{ex:rankcriterion} transports only
ranks until Proposition~\ref{ex:contacts} supplies the principal triples.
The specialization theorem for Hodge structures plays no role in this
argument. The two local primes used below need only witness a regular element in one factor at a time. They need not isolate a slot from its neighbours. In particular the labels $n$ and $2n-1$ meet $1$ on exactly the same divisor. Their distinction is instead visible around a preimage of $0$.

\begin{figure}[H]\centering
\begin{tikzpicture}
\node[outside] (a) at (0,0) {Dwork monodromy\\\cite[8.7--8.8]{ex:Katz}};
\node[assume] (b) at (5,0) {A finite pole and pairwise separation};
\node[inside] (c) at (10,0) {One Hilbert test\\Lemma~\ref{ex:hit}};
\node[inside] (d) at (2.5,-1.8) {Regular inertia and the determinant test};
\node[inside] (e) at (8,-1.8) {Rank comparison\\Theorem~\ref{ex:rankcriterion}};
\node[result] (f) at (5,-3.6) {Simultaneous Tate\\Theorems~\ref{ex:dwork} and~\ref{ex:introdw}};
\node[outside] (g) at (10,-3.6) {Power bounds\\\cite[11.1]{Series09}};
\node[result] (h) at (7.5,-5.4) {One auxiliary power\\Corollary~\ref{ex:onepower}};
\foreach \x/\y in {a/d,b/d,b/e,c/e,d/f,e/f,f/h,g/h} \draw[arr] (\x)--(\y);
\end{tikzpicture}
\figlegend
\caption{The symplectic arithmetic argument. The power bound assumes
semisimplicity on the repeated auxiliary cohomology as specified in
Corollary~\ref{ex:onepower}. Optional exceptional slots use
Proposition~\ref{ex:contacts} and the cycle inputs of Section~\ref{ex:inputs}.}
\end{figure}

\section{Tensor tests for exceptional groups}
\subsection{The trilinear class}

Throughout this section a projected cohomology group means the image
of a specified rational algebraic projector. Algebraicity of a class in
that image means that it is the class of a cycle with the indicated
coefficients on the ambient variety. Applying the projector to the
cycle gives the same class. The assertions concern these images only.

\begin{prop}[The cubic test]\label{gtwo:cubic}
Let $X$ be smooth projective of dimension $2a$ and let $\pi$ be a
rational algebraic correspondence over the ground field, idempotent
on cohomology and acting only in degree $2a$. Work either over
$\C$ in Betti cohomology with $F=\Q$, or over a number field $K$
in geometric \'etale cohomology with $F=\Q_\ell$. Put
\[
             V=\pi H^{2a}(X,F)(a).
\]
Suppose that the Hodge group of $V$, respectively the identity component
of its algebraic Galois group, acts after scalar extension as one of
\[
      (G_2,V_7),\qquad (E_8,\mathfrak e_8).
\]
Assume that an invariant nondegenerate symmetric form $b$ and its
inverse are algebraic as evaluation and coevaluation. Consider the
alternating form $\varphi$ given in a standard model by
\[
   (x,y,z)\longmapsto b(x\times y,z)
   \quad\text{or}\quad (x,y,z)\longmapsto b([x,y],z),
\]
respectively, and use $b$ to raise its three indices. Then algebraicity
of all Hodge classes, respectively of all Tate classes over every
finite extension, in all $V^{\otimes n}$ is equivalent to algebraicity
of a nonzero vector on the resulting line in
\[
     \bigwedge\nolimits^3 V\ \subset\
        \pi^{\otimes3}H^{6a}(X^3,F)(3a).
\]
On the arithmetic side the cycle for this test may be defined over a
finite extension of $K$.
\end{prop}

\begin{proof}\label{proof:loc1}
We justify the tensor assertion including its field of definition.
For $G_2$ the cross product is the imaginary part of octonion
multiplication. In the compact model the formula
$xy=-b(x,y)1+x\times y$ for imaginary octonions, with $b$ normalized
to the octonion metric, recovers the multiplication. Over an
algebraically closed field of characteristic zero there is also a
direct stabilizer calculation. The injection of $\mathfrak g_2$ into
$\mathfrak{so}(V_7)$ and the dual of the cross product give disjoint
irreducible summands of dimensions $14$ and $7$. Their sum has dimension
$\binom72$, so
\[
                \bigwedge\nolimits^2 V_7=\mathfrak g_2\oplus V_7.
\]
This proves uniqueness of the alternating trilinear invariant up to
scalar. The Lie stabilizer of $(b,\varphi)$ contains $\mathfrak g_2$.
If larger it would contain all of $\mathfrak{so}_7$, by irreducibility
of the quotient. The latter has no invariant alternating three-form.
Indeed in an orthonormal basis simultaneous sign changes in one index
of a coefficient and one outside it belong to $\mathrm{SO}_7$ and
negate that coefficient. Every component of the stabilizer normalizes
$G_2$. Its action by conjugation is inner since the Dynkin diagram
has no automorphism. By absolute irreducibility the remaining operator
is scalar, and $c^2=c^3=1$ implies $c=1$.
Compare \cite[proof of Proposition~5.1]{gtwo:Zheng}.

For $E_8$, identify $V$ with the Lie algebra of its group as a module.
The intertwining space is one-dimensional over $F$ by scalar extension
and Schur's lemma. Any nonzero intertwiner is invertible and transports
the bracket to $V$ up to a nonzero scalar. The invariant form is a
multiple of the Killing form, so the displayed trilinear tensor is
alternating. Its stabilizer together with $b$ preserves the bracket
and hence is exactly the adjoint group, again by the triviality of
diagram automorphisms. This proves descent of both designated lines,
without choosing an octonion basis or a Lie algebra basis over $F$.

We explain why a stabilizer calculation suffices here. Over $\C$ take
the real compact model in either case, normalize the positive invariant
form to the identity in an orthonormal basis, and choose the cubic real.
The complex stabilizer $G$ of the two forms is stable under conjugate
transpose. Indeed it is defined over $\mathbb R$ in this model and is
orthogonal, so $g^*=\overline g^{-1}$. Its intersection with the unitary
group is precisely the unitary stabilizer of the same tensors.
Schrijver's theorem \cite[Corollary~1.2]{gtwo:Schrijver} therefore
generates the mixed tensor invariants by the identity, the forms, their
Hermitian duals, tensor products and contractions. In these coordinates
the duals are the tensors with indices raised by $b^{-1}$. The identity
is obtained from $b$ and $b^{-1}$. Hence in each tensor degree the
invariants are spanned by permutations and contractions of products of
$b,b^{-1},\varphi$. This equality of subspaces holds over $F$.
Indeed invariants are kernels of the coaction minus the trivial coaction,
and spans of contraction expressions also commute with extension of
scalars. Over an algebraic closure the groups and representations have
the standard split models, with the two tensors determined up to scalars.
One can check the equality for those models over $\overline{\Q}$
by extension to $\C$, then extend to an algebraic closure of $F$ and
descend by faithful flatness.

Taking external products of cycles, permuting factors and composing
algebraic correspondences realize these operations. The even degrees
introduce no signs. In particular, when $b$ is restricted cup product
and $\pi$ is self-adjoint for Poincar\'e duality, evaluation is
integration of the cup product and coevaluation is the class of the
diagonal projected by $\pi\otimes\pi$. No inverse to an arbitrary
cohomological isomorphism is assumed algebraic here.

In the arithmetic case the preimage of the identity component is open
of finite index. Its invariants in each tensor power equal the union of
the invariants over finite extensions, since passing to finite index
preserves the connected closure. For a class fixed over $L/K$ finite,
take a finite Galois extension $L'/L$ defining the finitely many cycles
in an expression for it. For $f:X^n_{L'}\to X^n_L$ replace that
expression $Z$ by $[L':L]^{-1}f_*Z$. The resulting geometric class is
the average of the conjugates of the fixed class. This proves
sufficiency over $L$ and also shows why necessity tests the cubic
over a finite extension. The Betti converse follows by taking $n=3$.
\end{proof}

A pairing alone gives tensors only in even degrees, since each
contraction removes two indices. Thus the line in
Proposition~\ref{gtwo:cubic} is a genuine additional test. This
argument gives no obstruction to the existence of a cycle on that
line. For Yun's realizations, constructions of such cycles are precisely
among the geometric inputs below. There is no automatic passage from a
rank-seven representation to a rank-seven polarized odd-weight middle
summand. An alternating polarization on an odd-dimensional vector
space would be degenerate.

\newpage
\begin{cor}[Adjoint variants]\label{ex:adj}
In the adjoint representation of any absolutely simple adjoint group with trivial diagram automorphism group, including $F_4$ and $E_7$, the same metric and bracket test works under the realization hypotheses of Proposition~\ref{gtwo:cubic}. In adjoint type $E_6$ one may add a single symmetric invariant of degree $5$ on which the diagram involution acts by $-1$.
\end{cor}
\begin{proof}\label{proof:loc2}
The stabilizer of the bracket is the full automorphism group of the Lie algebra. Its quotient by inner automorphisms is the diagram group. For $E_6$ take the minuscule representation $R$ corresponding to an end of a long arm. For clarity we give the weight calculation, using the root data of \cite[Planche V]{ex:roots}. Normalize roots to squared length $2$. The corresponding fundamental weight $\omega$ satisfies $(\omega,\omega)=4/3$ by the inverse Cartan matrix. Its pairing with the highest root is $1$, so its weights are the single orbit of $\omega$, with multiplicity one. There are $51840/(2^4\,5!)=27$ of them since the stabilizer has type $D_5$. Each weight $\lambda$ differs from $\omega$ by a root-lattice vector. Consequently $(\lambda,\omega)\in4/3+\Z$, and Cauchy--Schwarz bounds the absolute value by $4/3$. Equality at $4/3$ occurs only once. The sum of the weights is zero by Weyl invariance, so the other values $1/3,-2/3$ have multiplicities $16,10$ respectively. The representation is therefore distinct from its dual. The opposition involution $-w_0$ on the diagram must be nontrivial and hence is the unique diagram involution. It carries $R$ to its dual. Thus $P(x)=\operatorname{tr}(dR(x)^5)$ changes sign under this involution, and at the Cartan element corresponding to $\omega$ it has value
\[
                  (4^5+16-10\cdot 2^5)/3^5=80/27.
\]
Polarize this polynomial. The minus space among the inner invariants descends to $F$, since the diagram quotient of order two has trivial automorphism group and acts canonically there. Choose a nonzero vector over $F$. Its stabilizer inside the bracket stabilizer is exactly the inner group. For the compact-model argument one may first use a real basis of that minus space over the compact real form. For an arbitrary chosen complex minus tensor, its Hermitian dual after identification by the metric could be a different minus tensor. To avoid this issue use the following observation. If $v$ is the chosen tensor and $w$ any minus tensor of the same degree, then $w\otimes v^\vee$ is fixed by the full automorphism group for any minus covector $v^\vee$. Choose one pairing to $1$ with $v$, possible by reductivity and the sign decomposition. The metric and bracket already generate the full automorphism invariants by the compact argument above applied to that group. Contracting with $v$ now produces $w$, in particular the needed dual. The same argument gives descent as before.
\end{proof}
These are tests on projected realizations. They provide no construction of an adjoint $E_6$ cycle or of a support for a nontrivial representation.

\section{Inputs, sampling and the mixed assertion}\label{ex:inputs}

Here are the exact external inputs for the exceptional application, retained as hypotheses to make the dependence on the recent preprints explicit.
\begin{enumerate}
\item We use the common open $S\subset\PP^1_K\setminus\{0,1,\infty\}$, smooth projective families $X_D\to S$ and rational relative Chow projectors $\pi_D$ of \cite[Theorem~A, Propositions~4.4, 5.1 and 5.2]{gtwo:Zheng}. Over a fixed number field $K\subset\C$, which may be enlarged, put
\[
 U_{D,s}=\pi_{D,s}H^{d_D}(X_{D,s}),\qquad
 V_{D,s}=U_{D,s}(d_D/2).
\]
We require the comparisons in the indicated representations on the
full arithmetic fundamental group over $K$ for each $\ell$, including
the action of components. In particular, after scalar extension the
entire normalized Galois image at each rational parameter lies in
$D$, acting in its stated representation. This distinction is needed
for transfer at a fixed field. The projectors are concentrated in the indicated even degrees. The normalized geometric representations are Yun's $7$ and $248$ dimensional systems. Their generic Hodge groups are split of the indicated types. At Hodge-generic parameters the individual Hodge tensors are algebraic and every rational isotypic part of each unnormalized tensor power is supported at its Hodge coniveau. The proof of \cite[Theorem~A(2)]{gtwo:Zheng} uses sources of dimension $d_\mu$ for a constituent of Hodge level $d_\mu$ in degree $D'$, with resulting codimension $(D'-d_\mu)/2$. A cohomological idempotent suffices for the operations here. In particular we do not infer Chow idempotence from \cite[Theorem~B]{gtwo:Severn}.
\item We use Yun's group-valued arithmetic realization over $\Q$ at rational parameters, full geometric monodromy, regular unipotent inertia at $1$ and inertia with semisimple part of order two at $0$ \cite[Theorem~3.2.2, Propositions~4.2.1 and 4.2.3, Theorem~4.3.1]{gtwo:Yun}. The comparison is on the smaller open $S$, but the geometric local systems extend across the extra removed points by their identification with the systems on the three-punctured line. We use the rational-parameter reductivity criterion of \cite[Proposition~4.4.1]{gtwo:Yun} as applied in \cite[Lemma~6.1]{gtwo:Zheng}. Section~\ref{ex:local} spells out the local uniformity required. We do not assume density along any nonlinear subsequence.
\item We use \cite[Definition~6.3 and Theorem~6.6]{gtwo:BBU} for $K$-geometric integral variations on an open of $\PP^1_K$. Among positive integers in the affine coordinate, the Hodge-generic points have natural density one. This is a one-variable input only.
\end{enumerate}

\begin{definition}\label{ex:pattern}
Fix $r\ge1$. Each slot $i$ consists of a family, a primitive nonzero integral linear form $L_i$ on $\mathbb A^r$ with first nonzero coefficient positive, and a nonconstant function $f_i\in\Q(x)$. We sample
\[
                         s_i(\mathbf n)= f_i(L_i(\mathbf n)).
\]
Parallel forms are thus identical. Exclude poles and points outside the family open. For the exceptional application we require each $f_i^{-1}(1)$ to contain a finite point over $\overline\Q$. For slots of the same type with $L_i=L_j$, require full connected geometric product for the two pullbacks along $f_i,f_j$ on their common open in the line.
\end{definition}

\begin{lem}[Local test for a pair]\label{ex:pairs}
For Yun's families of the same type the last condition holds if at some point of the line the two local monodromies cannot correspond under an automorphism of the adjoint group. In particular it holds for any two distinct nonconstant affine functions and for two polynomials with distinct reduced inverse images of $1$.
\end{lem}
\begin{proof}\label{proof:loc3}
Each pullback has full connected projection. After removing branch points and their inverse images the nonconstant map is a finite covering, so its fundamental group has finite-index image, and deleting further points preserves surjectivity onto the previous fundamental group. A proper connected subdirect product in this pair of simple adjoint groups is a graph by the Lie algebra argument below. More explicitly, the two kernels of projection are finite normal in the opposite groups, hence central and trivial. The graph of $\sigma$ is its own normalizer inside the product, since if $(a,b)$ normalizes it, $b^{-1}\sigma(a)$ centralizes the group. The entire monodromy, including its finite components, must then respect that graph. This proves the test.

At a point over $1$ local monodromy is a positive power of a regular unipotent, still regular by taking logarithms. At a finite point of a polynomial mapping away from $0,1$ monodromy is trivial. Over $0$ the power of the local element commutes with the nontrivial semisimple part of the original element. It cannot be regular unipotent. Indeed a regular unipotent lies in a unique Borel, hence its centralizer lies there. Its simple-root coordinates in the abelianized unipotent radical are all nonzero. The torus projection of any centralizing element therefore kills every simple root, which makes it trivial in an adjoint group. This proves the polynomial criterion. Finally if two different affine functions have the same inverse image of $1$, their zeros differ. At the zero of the first, the second takes neither $0$ nor $1$. The first inertia has nontrivial semisimple part and the second is trivial.
\end{proof}

For an effective pure rational Hodge structure $A\ne0$ of weight $w$, write $c(A)=\min\{p:A^{p,w-p}\ne0\}$. Support in codimension $c$ means vanishing on the complement of a closed algebraic subset of codimension at least $c$. We impose this at $c(A)$ for every rational sub-Hodge structure $A$ of a projected space before twisting it.

\begin{thm}[Mixed transfer]\label{gtwo:box}
Take any nonempty finite pattern of Definition~\ref{ex:pattern} with types $D_i\in\{G_2,E_8\}$ and any smooth projective $Y/K$. Assume inputs 1 and 2 for Tate,
and inputs 1--3 for the simultaneous conclusions. There is a single set of box density one on which the conclusions of Theorem~\ref{ex:intro} hold for
\begin{equation}\label{gtwo:products}
             H^j(Y^b)\otimes\bigotimes_i U_{D_i,s_i(\mathbf n)}^{\otimes m_i}.
\end{equation}
For the two Hodge conclusions alone $Y$ may be complex and the finite-preimage requirement at $1$ can be dropped. In this case only geometric monodromy is needed from input 2.
\end{thm}
\noindent\hyperref[ex:transferproof]{Proof in Section~\ref*{ex:cycles}.}
Affine functions as in Theorem~\ref{ex:intro} are written uniquely as rational affine functions of the normalized linear form. Lemma~\ref{ex:pairs} then gives the required pair condition. Both types can use the same parameter. Repeating an identical slot merely adds the exponents. If it were treated as an independent slot, the graph of the identity would give an immediate counterexample to group independence.

\begin{example}
For either type take $n,2n-1,n^2,n+1$ and in two variables add $(n-m)^2+3$. The first pair is separated at $0$ as above, while the square has two distinct points over $1$. The last label has contact roots $\pm\sqrt{-2}$ in the variable $n-m$. The split-prime condition below handles these roots without imposing any sign condition on $n-m$.
\end{example}

\section{A specialization theorem for simple factors}\label{ex:families}
Work over a number field $K\subset\C$. Consider finitely many smooth projective families on opens of the line, with relative algebraic projectors concentrated in even degrees $2a_i$. Write $V_i$ for the projected degree twisted by $a_i$. Use Definition~\ref{ex:pattern} for the sampling data, imposing the following general assumptions in place of the exceptional conditions.
\begin{enumerate}[label=(\roman*)]
\item The connected geometric Betti monodromy and the generic Hodge group coincide with an absolutely almost simple group $G_i$ over $\Q$. In each \'etale realization the connected geometric and connected arithmetic generic groups coincide with $G_{i,\Q_\ell}$ under comparison. Here arithmetic generic refers to the image of the arithmetic fundamental group. One may instead use compatible forms with the same absolute root data.
\item For parallel slots of isomorphic absolute Lie type, the two pullbacks have full connected geometric product on the line. This condition is geometric, so comparison gives it in both realizations.
\item On a common set of density one the individual connected arithmetic specializations at every $\ell$ either equal the designated group or contain a principal $\mathfrak{sl}_2$ in its Lie algebra after scalar extension. The specialized connected groups are viewed inside their generic groups.
\end{enumerate}
The principal condition means that the included triple is principal in the \emph{ambient} simple Lie algebra. In particular this assumption concerns a single factor at a time. We give a way to obtain it below.

\begin{thm}[Independent specialization]\label{ex:general}
Under (i), (ii) and the integer Hodge input of Section~\ref{ex:inputs}, for a fixed smooth projective complex variety $Y$ the joint Hodge group on the sum of the specialized $V_i$ and $H^*(Y)$ is
\begin{equation}\label{gtwo:hg}
                      H_Y\times\prod_i G_i
\end{equation}
on a density-one set, where $H_Y$ is the Hodge group on the whole graded cohomology of $Y$ defined by the Hodge circle. Independently, if $Y/K$ and (i)--(iii) hold, the connected arithmetic group including $H^*(Y)$ and $\Q_\ell(1)$ is
\begin{equation}\label{gtwo:gal}
                  H_{Y,\ell}^{\circ}\times\prod_i G_{i,\Q_\ell}
\end{equation}
on one set of density one for all $\ell$. Here $H_{Y,\ell}$ is the arithmetic closure for the auxiliary cohomology and Tate line alone, and the indicated forms are understood in (i).
\end{thm}

The Hodge circle acts by $z^{p-q}$ on type $(p,q)$ for $|z|=1$. We take the smallest rational algebraic group containing that action. It is connected since the circle lies in its identity component. Each degree is a semisimple module by polarizability and the equivalence in a fixed weight between rational circle-stable spaces and sub-Hodge structures. Their direct sum is faithful and semisimple, so its unipotent radical is trivial. This definition avoids making any identification of different weights when recovering substructures within a fixed degree.

\subsection{Graphs and parallel pullbacks}
We use the following elementary form of Goursat's argument. A Lie
subalgebra of $\mathfrak a\oplus\mathfrak b$ surjective on both sides
identifies the quotients of each side by its intersection with that
side. Indeed lift $x$ to $(x,y)$ and take the residue class of $y$
modulo the intersection with $\mathfrak b$. This is a well-defined
surjective Lie homomorphism with kernel the intersection with
$\mathfrak a$. If $\mathfrak b$ is simple and the subalgebra is
proper, the common quotient is $\mathfrak b$. When $\mathfrak a$
is a direct sum of simple ideals and a reductive auxiliary algebra,
a simple nonabelian quotient factors through one simple ideal, since
the images of the summands commute and are ideals. Induction adjoining
one simple factor at a time thus detects every failure of the product.
We work over $\Q$ on the Hodge side. A quotient so obtained is an
isomorphism on a rational simple ideal. Equality of Lie algebras gives
equality of connected algebraic groups inside the product in
characteristic zero.

For each slot let $W_i(x)=V_{i,f_i(x)}$ on the corresponding open. Its connected geometric group is still $G_i$ by the finite-cover argument. For nonparallel slots the map $(L_i,L_j)$ is a linear projection after a rational change of variables. The inverse image of the product of the two opens is thus that product times affine space. The two fundamental groups act independently. Restricting to the common open for all slots preserves this conclusion. Indeed loops in a smooth complex variety can be perturbed off a proper algebraic closed subset by transversality to a finite smooth stratification of real codimension at least two. For parallel slots use (ii), or the absence of a common simple quotient for differing types. Thus the connected joint geometric group is a product in both realizations.

For a fixed slot also consider $W_i(x)\oplus W_i(x+h)$, $h$ a positive integer. There is a finite puncture with noncentral local monodromy modulo the adjoint action on the connected geometric Lie algebra. Otherwise all finite loops would act trivially on this Lie algebra and, since they generate the fundamental group of a punctured affine line, so would the connected simple group. For every sufficiently large fixed $h$ its translate lies in the smooth open. A graph in the connected Lie algebra would have to be preserved by all monodromy under conjugation. The chosen loop acts nontrivially on the first Lie algebra and trivially on the second, a contradiction. This proof covers finite local monodromy and requires no infinite-order hypothesis.

\subsection{Hodge specialization and the collision count}
For each individual slot, each parallel pair, and each such translated pair the generic Hodge group is the indicated product. We include the argument relating geometric monodromy to the Hodge group.
The connected geometric group fixes the generic Hodge
tensors here. On the universal cover each rational flat tensor of
weight zero has an analytic locus of type $(0,0)$, given by membership
in $F^0$ and rationality. Outside the countably many proper such loci,
each tensor of that type stays of that type everywhere. In each
tensor construction these everywhere Hodge tensors form a monodromy
stable rational space. Its lattice from the integral local system is
preserved, and a polarization restricts to a positive definite form
there. A discrete lattice has only finitely many vectors of bounded
norm, so the monodromy on this space is finite. The connected closure
therefore fixes it pointwise. For a polarizable structure of weight zero the
stabilizer of all rational Hodge tensors is precisely the Hodge group.
Indeed Chevalley's stabilizer theorem realizes that group as the
stabilizer of a line in a rational representation of the ambient
general linear group. Such a representation embeds in a finite direct
sum of mixed tensors by the highest weight classification in
characteristic zero. The Hodge circle acts trivially on the rational
line, since its image in the real multiplicative group is compact
and connected. A generator thus has Hodge tensors as its components,
and fixing those components implies preserving the line. It follows
that the generic Hodge group contains the connected geometric closure. Its projections lie
in the individual generic groups, giving equality with their product.

Apply the integer Hodge theorem to the direct sums of the corresponding ambient smooth proper variations, modulo torsion and normalized to weight zero. Integral Tate twists are permitted, using the constant Tate structure and its dual, or equivalently tensoring all summands to a common even weight by powers of $H^2(\PP^1)$ before applying the theorem. Pullbacks and direct sums carry their filtered algebraic connections over $K$. Relative cycle projectors commute with parallel transport and have Hodge type $(0,0)$. The image of the ambient group on their images is the corresponding Hodge group by minimality of the group containing the circle. Consequently each of the listed generic groups is attained on a set of natural density one in the integer variable. We apply this also after replacing $x$ by $-x$, so signed intervals are allowed. Each shift is fixed before taking the density.

For each slot and individually generic integer $u$ put
\[
                 A_i(u)=\Lie\Hg(W_i(u))\subset\End(W_i(u))
\]
with its rational adjoint Hodge structure. An isomorphism of such structures intertwines the circle and hence the joint Hodge group. This is impossible if the joint group is the full product, since one factor acts nontrivially on only one side. Let $M_i(T)$ denote the largest multiplicity of one isomorphism class among $|u|\le T$. For all $h\ge h_0(i)$ the number $e_h(T)$ of equal-class pairs at distance $h$ is $o_h(T)$ by the translated-pair result. Partition $[-T,T]\cap\Z$ into successive blocks of size at most $N>h_0(i)$. For any one class, at most $h_0(i)$ occurrences in each occupied block lie within distance $<h_0(i)$ of its first occurrence. Pair every remaining occurrence to that first one. Thus
\[
 M_i(T)\le h_0(i)\left\lceil\frac{2\lfloor T\rfloor+1}{N}\right\rceil+
                       \sum_{h=h_0(i)}^{N-1} e_h(T).
\]
For fixed $N$ the first term still has order $T$. Dividing first by
$T$ and taking the upper limit removes the finite sum and gives
\[
 0\le\limsup_{T\to\infty}\frac{M_i(T)}{T}\le\frac{2h_0(i)}{N}.
\]
Now let $N\to\infty$. This proves $M_i(T)=o(T)$ without a bound
uniform in the shift.

Set $C=\max_i\sum_k |(L_i)_k|$. Each value of $L_i$ has at most $B^{r-1}$ preimages in the box, by solving for one coordinate. Each pair of values for nonparallel forms has at most $B^{r-2}$ preimages, by an invertible minor. Hence individual failures and parallel-pair failures cost $o(B^r)$ points. For a nonparallel pair the number of tuples with equal adjoint classes is bounded by
\[
              B^{r-2}(2CB+1)M_j(CB)=o(B^r).
\]
The derived algebra of $H_Y$ has finitely many rational simple ideals, each preserved by the connected adjoint action and carrying a fixed weight-zero Hodge structure. For each such ideal at most $B^{r-1}M_i(CB)$ points can identify it with $A_i$. A graph quotient in the joint Lie algebra identifies the corresponding adjoint structures because the circle preserves the graph. Outside this finite union every such graph is ruled out, proving \eqref{gtwo:hg}.

\section{Arithmetic independence from a single coefficient prime}

Rank independence is classical. Compare the stronger statement about characteristic-polynomial images in \cite[Proposition~6.12]{ex:LP}. We give the argument here to specify what remains valid without semisimplicity of the auxiliary.
\begin{thm}[Rank criterion for mixed independence]\label{ex:rankcriterion}
Let $R_0,\ldots,R_k$ be rational compatible systems of representations of a number field, meaning here finite-dimensional continuous $\Q_\ell$-representations
of the absolute Galois group of a number field such that, for each pair
of coefficient primes, both are unramified and their Frobenius
polynomials agree in $\Q[T]$ away from a finite set of places. Assume the connected algebraic groups $J_{i,\ell}$ for $i>0$ are semisimple at each prime. No reductivity is required of $J_{0,\ell}$. The connected joint group $J_\ell$ is their full product at every prime if it is so at one. More generally the integer
\[
            \delta_\ell=\sum_{i=0}^k\operatorname{rk} J_{i,\ell}
                                   -\operatorname{rk} J_\ell
\]
is independent of $\ell$ and vanishes exactly for the product. All ranks are absolute torus ranks. The independence of ranks itself requires no semisimplicity.
\end{thm}
\begin{proof}\label{proof:loc4}
Fix two primes and restrict to one finite extension killing components for both joint closures. This keeps all connected groups and preserves compatibility, since passing to residue degree $f$ replaces each eigenvalue by its $f$-th power. For any of these systems let $J\subset\mathrm{GL}_d$ be its now connected closure. Send an element to the coefficients of its characteristic polynomial. Over an algebraic closure its image equals that of a maximal torus $T$ by Jordan decomposition and conjugacy of maximal tori. The weights of the faithful representation separate torus points as an ordered list. Forgetting the order gives finite fibres, so the dimension of the closure of the image is $\dim T$. This reasoning also applies when $J$ has a unipotent radical.

By Chebotarev the good Frobenius conjugacy classes give the same closed image after taking Zariski closure. Indeed a polynomial vanishing on their coefficients vanishes by continuity and density on the Galois image and then by Zariski density on $J$. The common set of rational coefficient vectors has the same closure dimension over either coefficient field. In each bounded degree the vanishing equations are linear over $\Q$, and a finite subset spans their row space. Thus the ideal commutes with field extension. Apply this argument to the individual systems and their direct sum.

For the product test work over an algebraic closure. The joint connected group projects onto each connected factor since restricting to finite index preserves connected closure. Adjoin the semisimple factors successively to $J_{0,\ell}$. At each stage the increase in rank is the rank of the connected kernel, an ideal subgroup of the new semisimple factor by normality and surjectivity. Here additivity follows from the structure of connected linear groups in characteristic zero. Quotienting by the unipotent radical leaves rank unchanged and in the reductive quotient ranks add on central tori and simple ideals up to finite isogeny. More explicitly the unipotent radical maps onto that of a connected quotient since the quotient by its image is reductive, and its intersection with the connected kernel is the kernel's unipotent radical by characteristicity and normality. A proper connected normal subgroup of a semisimple group omits a simple ideal and hence has strictly smaller rank. Equality of ranks at all stages therefore forces the full kernels, which gives the product. The converse follows by additivity.
\end{proof}

For the projected systems used here compatibility can be seen without any semisimplicity conjecture. Spread a fixed fibre $X$ and its correspondence $\pi$ over a ring of integers away from finitely many places. At a good residue field of cardinality $q$, let $F_q$ be the $q$-power morphism. With transpose graphs acting by pullback, the correspondence trace formula gives
\[
 \operatorname{tr}(\mathrm{Frob}_q^h\mid\pi H^{2a}(a))
 =q^{-ah}\deg\bigl(\Delta_X\cdot(\pi\circ{}^t\Gamma_{F_q^h})\bigr).
\]
Indeed K\"unneth decomposition and Poincar\'e duality express this intersection as the alternating cohomological trace before the twist, and the projector leaves only one even degree. Good reduction identifies the realization by smooth proper base change. Newton's identities give compatibility. For $H^*(Y)$ one can separate degrees in the alternating zeta function by the distinct absolute values $q^{j/2}$ given by the Weil conjectures \cite{ex:Weil}. The cyclotomic line has geometric Frobenius $q^{-1}$.

\begin{lem}[A finite specialization test]\label{ex:hit}
For a lisse $\Q_{\ell_0}$-system on a nonempty open of $\mathbb A^r_K$, the specialized compact image over $K$ equals the generic compact image up to conjugacy for all but $O(B^{r-1/2}\log B)$ integral points in the box. The constant depends on the system, field, open and fixed prime.
\end{lem}
\begin{proof}\label{proof:loc5}
Shrink to the base change of an open $U/\Q$ using the product of conjugates of a defining polynomial for a principal open. The excluded hypersurface has $O(B^{r-1})$ points by induction on the variables. This shrinking preserves the image since connected finite \'etale covers of a normal integral base stay connected on dense opens.

Choose a stable integral lattice for the compact image $\Gamma$, by taking the sum of the translates of any lattice, bounded by a fixed multiple of it. Put $\Gamma_m=\Gamma\cap(1+\ell_0^m M_d(\Z_{\ell_0}))$. For $m\ge2$ the leading term identifies $\Gamma_m/\Gamma_{m+1}$ with a subspace of $M_d(\mathbb F_{\ell_0})$. Raising to the $\ell_0$-th power preserves that leading coefficient at depth $m+1$ by binomial expansion, including when $\ell_0=2$. These increasing subspaces stabilize at some $m_0$. A closed subgroup surjecting modulo $\Gamma_{m_0+1}$ therefore supplies every leading term at depth $m_0$, and by powering at every larger depth. Successive correction and closedness give all of $\Gamma$.

The kernel of this finite test is open in $\pi_1(U_K)$, itself open in $\pi_1(U)$. Take its normal core in $\pi_1(U)$. The resulting finite Galois cover over $\Q$ has full specialized group outside the stated exceptional set by \cite[Theorem~1.2]{ex:HIT} over $\Q$. To use the polynomial form of that theorem one takes a primitive element of the finite Galois function field and removes its denominators and discriminant, shrinking further so that the finite algebra is generated by that element. The action on its distinct conjugates is faithful. For a rational section the preimage of $\pi_1(U_K)$ in $G_\Q$ is $G_K$ after compatible basepoint choices. Surjectivity onto the core quotient thus gives surjectivity from $G_K$ onto the desired finite test. For the last implication, let $\Pi=\pi_1(U)$, $\Pi_K=\pi_1(U_K)$,
and let $N$ be the core, so $N\subset\Pi_K$. If the section
$\sigma$ has image surjecting onto $\Pi/N$, then for $x\in\Pi_K$
there is $\gamma\in G_\Q$ with $\sigma(\gamma)\in xN\subset\Pi_K$.
Thus $\gamma\in G_K$, and composition of $\Pi_K/N$ with the finite
test proves the assertion, even when $K/\Q$ is not normal.
\end{proof}

\begin{proof}[Arithmetic part of Theorem~\ref{ex:general}]\label{proof:loc6}
Apply Lemma~\ref{ex:hit} at one prime to the sum of all pullbacks, the auxiliary cohomology and the Tate line. Its generic connected arithmetic image contains the geometric product acting trivially on the auxiliary, lies in the indicated connected product, and projects onto the auxiliary connected group. It is therefore the product. Fix any specialization in this set. The compatibility calculation
after Theorem~\ref{ex:rankcriterion} applies to this fixed fibre, with
a possibly fibre-dependent finite set of bad reduction places. Write
$J_{i,\ell}$ for its individual connected groups, including the auxiliary
block $i=0$, and $J_\ell$ for their joint connected group. The rank part
of that theorem, which requires no semisimplicity, gives
\[
 \operatorname{rk}J_{i,\ell}
  =\operatorname{rk}J_{i,\ell_0}=\operatorname{rk}G_i\quad(i>0),
 \qquad \delta_\ell=\delta_{\ell_0}=0 .
\]
This is a comparison at a single tuple, so the exceptional set of
Lemma~\ref{ex:hit} is taken only at $\ell_0$.

Intersect with the set of (iii). For clarity, a connected subgroup of full rank containing a principal triple in a simple group must be the entire group. Over the algebraic closure choose coordinates with the principal triple $(e,h,f)$ in standard form. Then $h=2\rho^\vee$ is regular and $e$ has nonzero components in all positive simple-root spaces. The torus of the triple extends to a maximal torus of the subgroup, which is maximal in the ambient group by the rank equality. It lies in the unique maximal torus centralizing $h$. The Lie algebra of the subgroup therefore contains each simple-root component of $e$ separately and likewise all opposite components of $f$. The latter are nonzero since $[e,f]=2\rho^\vee$ has strictly positive simple-coroot coefficients, being the sum of the positive coroots. These root spaces generate the whole Lie algebra. Thus all individual groups are full. Theorem~\ref{ex:rankcriterion} now proves \eqref{gtwo:gal}. This use of rank would fail for arbitrary same-rank subgroups, for instance a maximal torus alone.
\end{proof}

\section{Uniform contact for rational labels}\label{ex:local}

\begin{prop}\label{ex:contacts}
Under inputs 1 and 2 the exceptional patterns of Definition~\ref{ex:pattern} satisfy (i)--(iii) of Section~\ref{ex:families}.
\end{prop}
\begin{proof}\label{proof:loc7}
The group-valued realizations and the geometric groups give (i). The pair assumption is (ii). We explain the uniformity at the rational specializations used for (iii), following \cite[\S6.1]{gtwo:Zheng}.

Spread the smooth proper model and the cycle projector after removing finitely many residue characteristics. Exclude also collisions of extra punctures with $1$. This list is independent of $\ell$, because the model and cycle are algebraic and smooth proper base change gives lisse cohomology at every invertible coefficient prime. Fix an allowed prime $p\ne\ell$ split in a Galois field containing $K$. At the strictly henselian neighbourhood of $1$ above $p$ let $z=s-1$. The horizontal inertia image is generated topologically by a regular unipotent $u$ and is pro-$\ell$. Indeed the closure of the integral powers of $u$ is obtained by evaluating the finite exponential polynomial $\exp(t\log u)$ for $t\in\Z_\ell$.

In any finite image quotient take $N$ the order of that inertia image. The Kummer cover $w^N=z$ is regular at the point, with parameters $p,w$, since $N$ is prime to $p$ and the base is split there. Over the generic point of the horizontal divisor it kills inertia by the tame ramification calculation. Away from that divisor the original finite cover was already \'etale. Normalizing the pullback, purity of the branch locus \cite[Exp.~X, Th\'eor\`eme~3.1]{ex:SGA} gives an \'etale cover everywhere, hence a trivial cover on the strictly henselian root neighbourhood. On a section $z=p^v\epsilon$ of positive contact $v$ the unit $\epsilon$ has an $N$-th root over the strict henselization by Hensel's lemma. The tame character on $z^{1/N}$ is therefore the $v$-th power of that on $p^{1/N}$. Passing through the finite quotients yields $u^v$ up to compatible choice of inertia generator and conjugacy. Its logarithm $v\log u$ is regular even if $\ell$ divides $v$.

For $s\in S(K)\cap\Q$ this supplies the local hypothesis over $\Q_p$, since the completion at our split place is $\Q_p$. The descended representation is unramified and pure of weight zero away from finitely many primes by its geometric realization over $K$ and purity. For purity, eigenvalues raised to the residue degree over $K$ have absolute value one. At $\ell$ the same realization is de Rham over $K$ and Hodge--Tate over $\Q$ by finite descent. Tensor constructions and subquotients extend these properties from the faithful realization to algebraic representations. These are the hypotheses in \cite[Proposition~4.4.1]{gtwo:Yun}, as checked in \cite[Lemma~6.1]{gtwo:Zheng}. They give a principal subgroup of the connected closure. Restriction back to $K$ preserves that component.

For slot $i$ write $f_i=A_i/B_i$ in coprime integral polynomials and choose a finite algebraic root $\alpha$ of $A_i-B_i$. Then $B_i(\alpha)\ne0$. Enlarge the splitting field to contain all selected roots. At split primes outside a fixed finite set choose a place and reduce $\alpha$ to $\bar\alpha\in\mathbb F_p$, keeping the denominator a unit. The congruence $L_i(\mathbf n)=\bar\alpha\bmod p$ has proportion $1/p$ because $L_i$ is primitive. It forces positive contact, except on the already excluded exact level $s_i=1$. All excluded exact levels and poles contribute $O(B^{r-1})$ points by the one-coordinate count. For a finite set $J$ of these primes the limiting proportion with fewer than two successes equals
\[
 \prod_{p\in J}(1-p^{-1})\left(1+\sum_{p\in J}(p-1)^{-1}\right)
 \le e^{-v_J}(1+2v_J),\qquad v_J=\sum_{p\in J}p^{-1}.
\]
Indeed the Chinese remainder theorem gives independence for this finite list in the box limit. The split primes have positive Chebotarev density, so $v_J\to\infty$ as $J$ exhausts them. Take upper density first and then enlarge $J$. Intersect over the finitely many slots. At least one of the two witnesses in each slot survives removing any prescribed $\ell$. This proves (iii) without taking a countable intersection of sets of density one.
\end{proof}

The finite-preimage condition in this proof cannot simply be omitted.
For $f(x)=1+1/x$ and any nonzero integer $u$ one has
$v_p(f(u)-1)=-v_p(u)\le0$ at every prime. The argument gives no
principal subgroup in that example. This concerns the method of
obtaining (iii), independently of the Hodge count.

\section{Cycles and supports}\label{ex:cycles}
\begin{proof}[Proof of Theorems~\ref{gtwo:box} and~\ref{ex:intro}]\label{proof:loc8}
\phantomsection\label{ex:transferproof}
Apply Theorem~\ref{ex:general} and Proposition~\ref{ex:contacts}. For the Hodge conclusions alone the contact argument is unnecessary. The same groups control all $Y^b$ by K\"unneth, since the action on $H^j(Y^b)$ is obtained from tensor powers of the graded auxiliary representation. In particular this step does not assert that the conjectures on $Y$ imply those on $Y^b$.

Put $Z=Y^b$, $w=j+\sum_i m_id_{D_i}$ and $P=\bigotimes_i\pi_{D_i,s_i}^{\otimes m_i}$. For ordinary classes $j$ must be even. With $c=w/2$ the cycle map is the usual map on the ambient product
\[
 \CH^c\left(Z\times\prod_i X_{D_i,s_i}^{m_i}\right)\otimes F
 \longrightarrow
 H^{2c}\left(Z\times\prod_i X_{D_i,s_i}^{m_i},F(c)\right)
\]
restricted on the target to the image of $1\otimes P$ by applying that correspondence to cycles. Over a finite extension $L/K$, take cycles over $L$, geometric cohomology with $F=\Q_\ell$ and the $G_L$-fixed target. Over $\C$ use $F=\Q$ and type $(0,0)$ after twisting. Concentration of the projectors forces exactly degree $j$ on $Z$.

Write $V_i=V_{D_i,s_i}$ for the normalized spaces at this tuple. For
even $j$ the projected space after twisting by $c$ is
\[
 H^j(Z)(j/2)\otimes\bigotimes_i V_i^{\otimes m_i}.
\]
For a product group acting on separate tensor factors, invariants
are the tensor product of the individual invariant spaces. Indeed
expanding against a basis in all other factors reduces invariance
under one group to invariance of each coefficient. Apply this
successively to \eqref{gtwo:hg}. Input 1 supplies cycles on the
exceptional factors and the Hodge hypothesis supplies the cycles on
$Z$. Their exterior products give the Hodge assertion.

\emph{The arithmetic group over a specified field.}
Fix $\ell$ and a finite extension $L/K$. Denote by $J_L$ the full
Zariski closure on the sum in \eqref{gtwo:gal} over $L$, and by
$H_{Y,\ell,L}$ its projection on the auxiliary block, including the
Tate line. We can check the following equality over
$\overline{\Q}_\ell$, writing $G=\prod_i D_{i,\overline{\Q}_\ell}$
in the given representations:
\[
                J_L=H_{Y,\ell,L}\times G.
\]
Indeed finite index preserves the identity component, so
\eqref{gtwo:gal} gives $\{1\}\times G\subset J_L$. The full group
lies inside the indicated product by the group-valued comparison of
input 1. For each $h\in H_{Y,\ell,L}$ lift $h$ to $(h,g)\in J_L$.
Multiplication by $(1,g^{-1})$ gives $(h,1)$. This proves the equality
even if the auxiliary closure is disconnected. Consequently, with
$G_L=\operatorname{Gal}(\overline K/L)$, the fixed space is
\[
 \left(H^j(Z)(j/2)\otimes\bigotimes_i V_i^{\otimes m_i}\right)^{G_L}
 =H^j(Z)(j/2)^{G_L}\otimes
                  \bigotimes_i(V_i^{\otimes m_i})^{G_L}.
\]
The equality descends to $\Q_\ell$ since invariants commute with
scalar extension. In this formula the individual exceptional
invariants coincide with their connected invariants.

\emph{Specializing the individual cycles.}
The last assertion of \cite[Theorem~A(2)]{gtwo:Zheng} already gives
algebraicity of transported exceptional invariants at every geometric
parameter. We give the specialization argument from its Hodge-generic
case to make explicit why the arithmetic transfer needs no integer
Hodge specialization. Fix a slot $i$ and an exponent $m=m_i>0$.
Choose a Hodge-generic complex parameter $s_*$ transcendental over
$\overline{\Q}$ in its family. The proper Hodge loci on the
universal cover of the curve are countably many discrete sets, so
such a choice exists. By input 1 take cycles representing a basis
of the Hodge classes in $V_{D_i,s_*}^{\otimes m}$. Its size is
\[
 d_{i,m}=\dim\left((V_{D_i,s_*}\otimes\C)^{\otimes m}\right)^{D_{i,\C}}.
\]
We explain why $d_{i,m}$ independent projected cycle classes exist
also at $s_i$, without presuming any specialization map on arbitrary
Hodge classes.

The embedding $\overline\Q(S)\hookrightarrow\C$ sending the parameter
to $s_*$ identifies the fibre with the complex base change of the
generic fibre. The finitely many cycles may first be taken over a
finite extension of $\overline\Q(S)$. Indeed spread them over a
smooth connected variety of finite type over the algebraic closure of
that function field in $\C$, shrinking for flatness. On the constant
ambient variety the cohomology classes are locally constant by the
relative cycle class construction. A closed point therefore gives the
same classes and only finitely many algebraic coefficients occur.
Normalize the base curve in a common finite extension and take closures
of the cycles on the pulled-back smooth proper family of $m$-fold
products. At a point over $s_i$ use restriction to the fibre, or
equivalently intersection with that Cartier divisor. The normalized
curve is smooth in characteristic zero. Restrictions of a global cycle
class form a locally constant section of the cohomology local system
by smooth proper base change, and the relative projectors commute
with this restriction. Parallel transport thus preserves the
independence of these projected classes. The resulting cycles at $s_i$
are defined over $\overline\Q$, hence over some finite extension of $K$.

Comparison preserves the rank of this family of classes. Their
\'etale realizations are fixed by a finite-index subgroup, and
therefore by the connected arithmetic group. By \eqref{gtwo:gal} and
the common absolute representation, its invariant space has dimension
$d_{i,m}$. The classes span it and, by the full group calculation,
are fixed already over $L$. The normalized trace in
Proposition~\ref{gtwo:cubic} descends each representative to $L$.
For $m=0$ the invariant is the unit. The hypothesis of Tate
surjectivity on $H^j(Z)$ at this very $L,\ell$ now suffices by taking
external products. All choices of cycles may depend on $m,L,\ell$,
while the set of tuples was fixed by the group calculation alone.

\emph{Supports before the Tate twist.}
To reserve $L$ for the field of definition, write $U_\alpha=U_{D_\alpha,s_\alpha}$
and decompose each
untwisted $U_\alpha^{\otimes m_\alpha}$ into rational isotypic
components $I_{\alpha,\lambda}$. Each has the form
$L_{\alpha,\lambda}\otimes M_{\alpha,\lambda}$, with the first
factor absolutely irreducible and the second a trivial multiplicity
space of type $(0,0)$. Indeed the groups are split, and one gives
the first factor the full weight of the tensor power. In a tuple
of these components put
\[
    L_*=\bigotimes_\alpha L_{\alpha,\lambda_\alpha},\qquad
    M=\bigotimes_\alpha M_{\alpha,\lambda_\alpha}.
\]
Because of \eqref{gtwo:hg}, $L_*$ is absolutely irreducible for the
exceptional product. The projection of a rational sub-Hodge structure
$A$ of \eqref{gtwo:products} onto this tuple, if nonzero, is
$L_*\otimes W$ for a sub-Hodge structure
$W\subset M\otimes H^j(Z)$. Indeed applying
$\operatorname{Hom}_{\prod D}(L_*,-)$ recovers the multiplicity space,
stable under $H_Y$. Evaluation recovers the entire projection by
semisimplicity and $\operatorname{End}_{\prod D}(L_*)=\Q$.
Taking extreme nonzero Hodge components in a tensor product gives
\[
 c(A)\ \le\ c(L_*\otimes W)
       =\sum_\alpha c(I_{\alpha,\lambda_\alpha})+c(W).
\]
Every coordinate image of $W$ in $H^j(Z)$ has coniveau at least
$c(W)$ when nonzero. By the assumption on $Z$ the finite union of
their supports has codimension at least $c(W)$. Use the first input
for each exceptional isotypic component and take the product of all
these closed supports with that union in $Z$. The projected classes
are supported on the product. In fact each factor lifts to cohomology
with supports by the localization sequence, and external products of
the lifts have support in the product of the closed subsets. Its
codimension is at least the displayed sum. Taking the finite union over
nonzero projections proves the assertion for $A$. The zero array
gives all the stated converses. This proves Theorem~\ref{gtwo:box}.
Applying Lemma~\ref{ex:pairs} after normalization of the affine
functions, with one slot of each type at each parameter, proves
Theorem~\ref{ex:intro}.
\end{proof}

\begin{cor}[A sequence with simultaneous independence]\label{gtwo:seq}
Under the same inputs, for each fixed $Y/K$ there exists an infinite
sequence of distinct positive integer parameters for which the three
conclusions of Theorem~\ref{gtwo:box} hold on every finite subsequence.
\end{cor}

\begin{proof}\label{proof:loc9}
Having chosen a finite list, apply the one-parameter case with both types and auxiliary
variety the product of $Y$ and all previous ambient varieties of both
types. Choose a new integer from its density-one set outside the list.
In the proofs of \eqref{gtwo:hg} and \eqref{gtwo:gal} the new
exceptional groups are independent of the entire auxiliary group.
Passing to the image on the earlier projected summands and $Y$
preserves this independence. For the arithmetic image one includes
the cyclotomic character for the twists, as in \eqref{gtwo:gal}.
Induction gives the two product formulas for the list. Projection
gives them for every sublist. The last proof now applies directly,
without any Hodge or Tate assumption on the earlier ambient varieties.
\end{proof}

\begin{cor}[Homological and numerical realizations]\label{ex:mot}
On the density-one set of Theorem~\ref{gtwo:box} with $Y$ a point, let $M_i=(X_{D_i,s_i},\pi_{D_i,s_i})(d_{D_i}/2)$. The rigid idempotent-complete rational tensor categories generated by these objects over $K$ modulo Betti homological and modulo numerical equivalence are both equivalent via realization to
\[
                   \operatorname{Rep}_{\Q}\bigl(\prod_i D_i\bigr).
\]
Here the generators are the normalized summands alone.
\end{cor}
\begin{proof}\label{proof:loc10}
We detail the extension of \cite[proof of Corollary~1.1 and Lemma~7.1]{gtwo:Zheng} to this situation. The individual arithmetic images lie in the indicated groups by the group-valued realization. Thus the full arithmetic image closure already equals the product by \eqref{gtwo:gal} after discarding the Tate line. On tensor words and duals the Hodge tensors are the product invariants by \eqref{gtwo:hg}. Their algebraic representatives over finite extensions are fixed in realization by the full arithmetic group, since it is connected. Averaging down to $K$ preserves their classes by comparison. For duals we use the individual duality correspondences modulo homological equivalence of \cite[Lemma~7.1 and proof of Corollary~1.1]{gtwo:Zheng} as an additional input to this corollary. Each normalized generator is self-dual there by the invariant symmetric form. Tensoring these individual identifications realizes both directions of duality over $K$, so ordinary tensor powers suffice for the preceding spanning argument. Thus every Hodge morphism between tensor words is realized by a correspondence over $K$ via rigidity. The same holds on summands by composing with their projectors.

Betti realization modulo homological equivalence is faithful, by K\"unneth and Poincar\'e duality applied to the projected correspondence, and fullness was just proved. Every representation of the product is a summand of sums of tensor words and duals in the faithful direct sum of the $V_i$. Indeed their matrix entries and inverse matrix entries generate the coordinate ring and each finite-dimensional comodule embeds in copies of the regular comodule. Finite collections of matrix coefficients occur in the coefficient spaces of finite sums of such words, and complete reducibility splits the resulting subquotients. This proves the first equivalence.

For a nonzero morphism $u$ between realized summands choose rational polarizations of the pure weight-zero Hodge structures. Its adjoint $u^\dagger$ is a Hodge morphism, hence algebraic by fullness. With the positive Hermitian forms obtained using the Weil operators one has $\operatorname{tr}(u^\dagger u)>0$. This is the degree pairing of the two correspondences by the trace identity, as every generator has even cohomological parity. Thus no nonzero homological morphism becomes numerically zero. Homological triviality implies numerical triviality by compatibility with intersection degrees. Idempotent completion therefore gives the same category in the numerical quotient. This argument supplies no lifting of a general homological projector to a Chow idempotent.
\end{proof}

\section{Dwork factors with a finite pole}\label{ex:dwsec}

The role of the contact point depends on the local system.
For the Dwork summand the required single Jordan block occurs at
infinity. Passing to its endomorphisms puts the odd weight into the
even-degree setting of Section~\ref{ex:families}.

\subsection{The projected factors and the sampling rule}
In each of finitely many Dwork slots $h$ take $N_h=2g_h+1$ with
$g_h\ge1$. Suppress the slot for the moment. Let the positive
integers $w_1,\ldots,w_N$ be pairwise coprime, with each $w_i$
dividing $d=\sum_i w_i$. Set $m=N-2$ and, for $t^d\ne1$, put
\[
 \begin{aligned}
  X_t&:\ \sum_{i=1}^N w_i x_i^d=dt\prod_{i=1}^N x_i^{w_i}
                      \quad\text{in }\PP^{N-1},\\
  A&=\ker\left(\mu_d^N\xrightarrow{\,\prod z_i^{w_i}\,}\mu_d\right)
                          /\mu_d,\qquad
  W_t=H^m(X_t)^A .
 \end{aligned}
\]
The projective space is ordinary, and the weights affect the equation
and the diagonal action. The denominator in $A$ is diagonal.
Write $H$ for the hyperplane class. The cohomological projector is
\[
 \Pi_t=\frac{1}{|A|}\sum_{\gamma\in A(\overline K)}[\Gamma_\gamma]
       -\frac1d\sum_{a=0}^{m} H^{m-a}\boxtimes H^a .
\]
The first term descends by Galois averaging. The hyperplane lines
are fixed by $A$ and the second term acts as identity on them by
$\int H^m=d$. They exhaust cohomology off the odd middle degree
by weak Lefschetz and duality. Transposition permutes both sets of
terms, so $\Pi_t$ is self-adjoint. Thus the restricted pairing is
perfect and its inverse is the projected diagonal, up to the ordering
sign. The construction works in families, as in \cite[\S7]{Series11}.

Take parameters $t_h=f_h(L_h(\mathbf n))$ with the forms and
nonconstant rational functions of Definition~\ref{ex:pattern}.
For arithmetic assertions require $f_h$ to have at least one
finite pole over $\overline\Q$. For parallel Dwork slots of equal
rank require full connected geometric product on the two
projective representations. For example, this holds if a pole of
one is a smooth finite parameter of the other after pullback.
Indeed local monodromy is then nontrivial in just one adjoint group,
ruling out a graph by the argument of Lemma~\ref{ex:pairs}. An
optional list of exceptional slots satisfies
Definition~\ref{ex:pattern} with its original contact condition for
the arithmetic assertion. There is no common simple type between
the two lists.

\begin{thm}[Mixed products with Dwork factors]\label{ex:dwork}
Fix a nonempty combined list as above, a number field $K$ and a
smooth projective $Y/K$. In the presence of exceptional slots
take $K$ as in Section~\ref{ex:inputs} and assume inputs 1 and 2.
There is a set of box density one, simultaneous for every prime
$\ell$ and finite extension $L/K$, on which the equivalence of
Theorem~\ref{ex:intro} for rational Tate holds with the products
\begin{equation}\label{ex:dwword}
 H^j(Y^b)\otimes\bigotimes_i U_{D_i,s_i}^{\otimes m_i}
               \otimes\bigotimes_h W_{t_h}^{\otimes u_h}
 \qquad (b,j,m_i,u_h\ge0).
\end{equation}
Here the right side of the equivalence quantifies over both arrays
of multiplicities. For a point as auxiliary all classes in this
assertion are spanned over the ground field, even if one first
allows finite extensions.

For the Hodge assertions assume input 3 for the individual, parallel
and translated variations of Section~\ref{ex:families}, including
the endomorphism variations below. Then the same equivalence holds
for ordinary rational Hodge. Generalized Hodge on
\eqref{ex:dwword} for all indices is equivalent to generalized Hodge
on every $Y^b$ and the following conditions for each Dwork slot,
where $m=N_h-2$ and $2\le k\le g_h$:
\[
 P_{h,k}:=\ker\!\left(\Lambda^k W_{t_h}\longrightarrow
                  \Lambda^{k-2} W_{t_h}(-m)\right)
       \ \subseteq\ N^{\binom{k}{2}}H^{km}(X_{t_h}^k,\Q).
\]
The arrow contracts with the alternating form, and $N^c$ means
support in codimension at least $c$. For Hodge alone the auxiliary
may be complex and both the pole and contact requirements may be
omitted. Pairwise geometric separation is retained.
\end{thm}
\begin{proof}\label{ex:dwproof}
\emph{Projective groups.}
By Katz \cite[Lemma~2.1, Theorem~8.6, Corollary~8.7 and
Lemma~8.8]{ex:Katz} the family is smooth on this open, the invariant
variation has rank $2g=N-1$, each middle Hodge number of that
variation equals one, and the geometric group is $\Sp_{2g}$.
Inertia at infinity acts by one unipotent Jordan block.
The hypotheses on the $w_i$ are precisely condition (2) of his
Lemma~8.8. The equality with primitive invariants uses odd middle
degree. Work with
\[
 E_t=W_t^{\otimes 2}(m)\simeq\End(W_t)
       \subset H^{2m}(X_t^2)(m),
\]
cut out by $\Pi_t\boxtimes\Pi_t$. Its geometric group is the adjoint
group $\mathrm{PSp}_{2g}$. The arithmetic image acts by conjugation
through symplectic similitudes, whose image under conjugation equals
this same group over an algebraic closure. The Hodge circle preserves
the form on $W_t$. Thus the generic Hodge group on $E_t$ is also
the indicated adjoint group, by the generic tensor argument in
Section~\ref{ex:families}. The first two conditions of that section
now hold for the combined list.

\emph{A common set of pole witnesses.}
Write $f_h=A_h/B_h$ in coprime integral polynomials. Choose an
algebraic root of each nonconstant $B_h$ and restrict to primes
split in a common finite Galois field containing those roots and
$K$. Outside a fixed finite set, reduction of the root makes $B_h$
zero and $A_h$ nonzero, and the prime divides none of the degrees
$d$. Thus prescribing this residue for $L_h$ has proportion $1/p$
and gives $v_p(t_h)<0$ after excluding exact poles. Each forbidden
level or exact pole costs $O(B^{r-1})$ tuples in the box of side
$B$, by solving for one coordinate. The finite-prime calculation in
Proposition~\ref{ex:contacts} now supplies two distinct pole primes
for each slot on a set of box density one. The estimate uses only
the residue proportions and the divergence of the prime reciprocal
sum. It needs no exceptional-family input. For any $\ell$ choose a
witness $p\ne\ell$. With $z=1/t$ the Kummer calculation in that
proposition applies at infinity, as in \cite[Lemma~7.1]{Series11}.
It gives a single-block unipotent with logarithm $D$ and, for an
arithmetic Frobenius lift $s$ at $p$,
\[
                       s D s^{-1}=pD .
\]
Indeed the horizontal monodromy is unipotent and the local contact
order $-v_p(t)$ multiplies its logarithm by a nonzero scalar.

\emph{Reductivity at the selected specialization.}
We detail the rational case of \cite[Lemma~5.3]{Series11}, using the
determinant argument of \cite[Lemma~7.3]{Series09}. Compare also
Yun \cite[Proposition~5.8 in the published version]{gtwo:Yun}.
Since $t$ is rational, begin over $\Q$. Set $a=2g$ and
$F_i=\ker D^i$ in $W_t$ with $F_0=0$. A nonzero proper
$G_\Q$-submodule of dimension $r$ would be $F_r$, because the
submodules of a single nilpotent block are exactly this flag. The
character
\[
                (\det F_r)^a(\det W_t)^{-r}
\]
would have finite order. In detail, both determinants come from
stable subspaces of one smooth projective cohomology degree over
$\Q$, so they are cyclotomic powers times finite characters by the
cited lemma. The ratio has weight zero by purity at good primes,
forcing the cyclotomic exponent to vanish. On the other hand $s$
preserves the flag. If $\alpha$ is its eigenvalue on $F_1$, its
eigenvalue on $F_i/F_{i-1}$ is $p^{1-i}\alpha$, because $D$
identifies each successive quotient with the preceding one. Hence
\[
 \frac{\det(s|F_r)^a}{\det(s|W_t)^r}
 =\frac{(\alpha^r p^{-r(r-1)/2})^a}
        {(\alpha^a p^{-a(a-1)/2})^r}
 =p^{ar(a-r)/2}.
\]
This is not a root of unity. Thus $W_t$ is irreducible over
$\Q_\ell$. The unipotent radical of the connected closure has
nonzero fixed vectors by triangularization over an algebraic closure
and descent of the fixed space. It is normal in the full closure,
so fixes everything. Faithfulness makes the radical trivial.
The connected closure on $E_t$ is also reductive, being its image.
Passing to $K$ preserves these connected groups.

\emph{Upgrading the rank.}
Apply Lemma~\ref{ex:hit} at one prime to the $E_t$, the normalized
exceptional slots, $H^*(Y)$ and the Tate line together. As in the
arithmetic proof of Theorem~\ref{ex:general}, the generic connected
group is the full product on these blocks, with $Y$ and the line
forming one block. Compatibility on $E_t$ follows from its even
degree and algebraic projector by the trace computation after
Theorem~\ref{ex:rankcriterion}. Thus at every prime the connected
projective group of a Dwork slot has rank $g$, and the joint rank
defect is zero. Intersect this one Hilbert set with the pole set
and, when needed, the exceptional contact set. All these conditions
are simultaneous in $\ell$.

For clarity, the full-rank reductive subgroup just obtained contains
the regular unipotent in $\mathrm{PSp}_{2g}$, since the closure of the
powers of a unipotent element is connected. Take its connected lift
through the central isogeny from $\Sp_{2g}$. This is reductive of
rank $g$ and contains the one-parameter unipotent subgroup with
logarithm $D$, since the differential identifies the Lie algebras.
Choose a Borel of the lift containing that subgroup and a maximal
torus in the Borel. This torus is maximal in $\Sp_{2g}$ by rank.
Extend the Borel to one of $\Sp_{2g}$ and use the corresponding
ordered symplectic basis $e_1,\ldots,e_g,f_g,\ldots,f_1$.
The strictly upper triangular matrix $D$ has no zero immediately
above the diagonal since $D^{2g-1}\ne0$. Its components in every
simple positive root space are therefore nonzero. Torus stability
puts each of these one-dimensional spaces in the Lie algebra of
the lift. Reductivity supplies the opposite roots for the same torus.
The simple root spaces of both signs generate the full Lie algebra.
This proves equality, including for $g=1$. The exceptional projections
are full by Proposition~\ref{ex:contacts} and the arithmetic proof
of Theorem~\ref{ex:general}. The zero rank defect now gives the product
by Theorem~\ref{ex:rankcriterion}.

\emph{Returning to the original factors.}
For Hodge the projective product follows directly from the Hodge
part of Theorem~\ref{ex:general}. In either realization the joint
connected group on the original letters maps onto this product
with its auxiliary block. At Lie algebra level take the kernel of
projection to the auxiliary block and the normalized exceptional
letters. On each $W_t$ the multiplier has zero differential on the
kernel, since it is a power of the Tate character in the arithmetic
case and trivial for the circle. Thus this kernel lies in
$\bigoplus_h\mathfrak{sp}(W_{t_h})$ and maps onto its adjoint
Lie algebra, with zero kernel. It equals the entire sum. Connectedness
and the dimension of the symplectic product give the independent
$\prod_h\Sp(W_{t_h})$ acting trivially on the remaining factors.
The same conclusion holds after every finite extension.

Odd multiplicity in a Dwork slot kills all invariants by the central
sign. In even multiplicity the symplectic invariant theorem
\cite[Corollary~5.5]{Series11} spans them by products of inverse
pairings. Each pair absorbs twist $m$ and is algebraic over the
base by the projected diagonal. After these twists the entire
arithmetic group fixes the pair tensors, so the remaining coefficients
are precisely the fixed classes on the auxiliary and exceptional
part at the specified $L,\ell$. The argument in
Section~\ref{ex:cycles} applies to that part. Without exceptional
slots only the auxiliary remains. Conversely all the extra exponents
can be zero. If $Y$ is a point the connected exceptional invariants
and the twisted pair tensors are already fixed over $K$, and
normalized trace descends their representing cycles to $K$.

\emph{Supports.}
The positive circle exponents on $W_t$ are $2g-1,2g-3,\ldots,1$.
The largest exponent on the $k$th primitive column is the sum of
the first $k$ of these, namely $k(2g-k)$. Hence its coniveau is
$(km-k(2g-k))/2=\binom{k}{2}$. By
\cite[Theorem~C and the proof of Theorem~5.1]{Series09}, these
column conditions support every isotypic component of each
$W_t^{\otimes u}$ at its Hodge coniveau. Explicitly, a highest
weight with column multiplicities $b_k$ is obtained from the tensor
of the corresponding highest wedges. To reach length $u$ insert
$q=(u-\sum_k kb_k)/2$ inverse pairings. For an occurring highest
weight $q$ is a nonnegative integer by the signed weights of the
standard representation. The symplectic pairing diagrams span
all embeddings of the simple type: a contraction between two
source indices kills its highest vector, whose entries lie in
one isotropic subspace. All surviving maps therefore permute
outputs and insert those $q$ pairings. The resulting supports have
codimension at least $\sum_k b_k\binom{k}{2}+qm$, exactly the index
given by the highest circle exponent. The case $k=1$ needs no test.

These symplectic groups are split, so their individual simple types
are absolutely irreducible over $\Q$. The multiplicity-space and
external-support argument of Section~\ref{ex:cycles} now applies
with these factors included. Necessity follows by taking all
extra exponents zero for the auxiliary tests and by taking only
$k$ copies of one slot and $Y^0$ for its primitive column.
This proves Theorem~\ref{ex:dwork}. Distinct $g_h$ require no
pair test, and $1+1/n$ has a finite pole. The unweighted case
without exceptional slots therefore proves Theorem~\ref{ex:introdw}.
\end{proof}

\subsection{A bound independent of the moving ranks}
The next reduction uses only the numerical size of the auxiliary.
To shorten the remaining Tate tests we need to control the repeated
auxiliary cohomology.

\begin{cor}[One auxiliary power]\label{ex:onepower}
Assume the respective hypotheses of Theorem~\ref{ex:dwork} or
Theorem~\ref{gtwo:box} and let $Y$ be geometrically connected.
Put $\beta=\sum_j\dim H^j(Y)$. Use the following bounds from
\cite[Corollary~10.2 and Theorem~11.1]{Series09}:
\[
\begin{array}{ll}
 B_{\rm H},B_{\rm M}\text{ at }b=\beta,\ h=\beta-1
    &\text{ordinary and generalized Hodge},\\
 P_* B_*\text{ at }n=1+\beta
    &\text{Tate over a fixed }L\text{ at }\ell,\\
 B_*\text{ at }n=1+\beta
    &\text{Tate over every finite }L/K\text{ at }\ell.
\end{array}
\]
For the two arithmetic rows assume $H^j(Y)$ semisimple for every
$j$ at $\ell$ over $L$ and $K$, respectively. On the same density-one
set, the assertion in each row for all projected products, all
auxiliary exponents and all degrees is equivalent to that assertion
on $Y^B$ at the indicated bound, with the primitive columns of
Theorem~\ref{ex:dwork} added in the generalized case. For the last
row the single-power test is potential Tate surjectivity. Each
bound is $\exp(O((1+\beta)^2\log(2+\beta)))$.
\end{cor}
\begin{proof}\label{ex:powerproof}
Testing $Y^B$ tests every smaller power. Pull back a class or a
substructure under the projection and restrict at a point on the
unused factors. For coniveau this restriction preserves the index
by \cite[Lemma~8.1]{Series11}. Over a prescribed number field use a
closed point divided by its degree, a rational correspondence
providing the same left inverse. Potential Tate surjectivity at a
fixed prime is equivalent to the assertion over all finite extensions:
every potential class is fixed over one, and the normalized trace
of a representing cycle over a larger extension descends a fixed
class to its field of invariance. Now apply the cited bounds with
$Y$ as the sole repeated variety, followed by the corresponding
mixed transfer. Conversely setting every moving multiplicity to
zero tests $Y^B$, and the columns are necessary as above. The
arithmetic equivalence concerns one prime at a time even though
the set of parameters is common to all primes.
\end{proof}

If the field $L$ in the second row or $K$ in the last row contains
no CM subfield, the corresponding semisimplicity hypothesis can
be dropped. Indeed the short tests just extracted from the one
power force semisimplicity by \cite[Theorem~11.4 and
Corollary~11.5]{Series09}. This uses the short tests in all degrees.

\begin{cor}[K3 surfaces and a moving plane cubic]\label{ex:k3}
Assume the Hodge inputs of Theorem~\ref{ex:dwork} for one ordinary
plane cubic and, optionally, an exceptional pattern. Take the K3
removal theorem \cite[Corollary~E]{Series11} as input.
Fix a finite list of projective complex K3 surfaces $S_a$ with
transcendental spaces $T_a$ satisfying
\[
 \dim T_a=5\qquad\text{or}\qquad
 \bigl(\dim T_a=6,\ \End_{\mathrm{HS}} T_a=\Q,\ i_W(T_a)=2\bigr),
\]
where $i_W$ is the rational Witt index of the cup form.
Fix any product $R$ of projective complex K3 surfaces. There is one
set of box density one on which generalized rational Hodge for all
the following summands, in all degrees and for all $v_a,u,m_i\ge0$,
is equivalent to generalized rational Hodge for $R$:
\[
 H^*\left(R\times\prod_a S_a^{v_a}\times X_t^u\right)
     \otimes\bigotimes_i U_{D_i,s_i}^{\otimes m_i},
 \qquad X_t:\ x^3+y^3+z^3=3txyz .
\]
In particular the conclusion holds for $R$ a point or one arbitrary
projective K3 surface. With no exceptional factors the assertion
concerns the full cohomology of the displayed varieties.
\end{cor}
\begin{proof}\label{ex:k3proof}
Use $Y=R\times\prod_a S_a$ once in the group calculation of
Theorem~\ref{ex:dwork}. The cohomology of
$R\times\prod_a S_a^{v_a}$ is obtained from tensor powers of
$H^*(Y)$ by taking the unit on the unused positions and applying
K\"unneth. Independence of the moving groups therefore holds for
all these auxiliaries on that same set. The input
\cite[Corollary~E]{Series11} gives exactly the generalized assertion
on them from that on $R$. For the plane cubic $g=1$, so the rank-two
invariant part exhausts $H^1$ and there are no primitive support tests
with $k\ge2$. The classes of the unit and a point account for $H^0$
and $H^2$. Their external products raise support codimension by the
number of point factors, exactly the shift of both Hodge indices.
Thus the support argument for \eqref{ex:dwword} covers each
K\"unneth summand. Their direct sum is covered by taking the finite
union of supports of the projections of a substructure, since these
projections preserve its lower bound on Hodge indices. Setting all
multiplicities to zero proves the converse.
\end{proof}

\section{Scope and open questions}
The finite-pole argument provides no simultaneous assertion for
unrestricted integer Dwork parameters. For instance, a polynomial
has no finite pole. For $g=2$ the primitive test is still a rank-five
support problem on a square, unrelated to the transcendental rank-five
hypothesis on a K3 surface in Corollary~\ref{ex:k3}.
The density set constructed here depends on the auxiliary and on the number of positions. It may exclude specified integers. A uniform assertion at prescribed points would require an argument distinguishing the relevant adjoint structures or providing cycles for the correspondences that link them. None of the arguments controls integral saturation. The identification of the exceptional realizations, the individual
cycle and support constructions, Yun's reductivity criterion and the
integer Hodge theorem remain external inputs. The simultaneous Tate
transfer uses specialization of algebraic cycles from a very general
fibre and avoids the integer Hodge theorem. In particular the independent $G_2$ construction gives no separate verification for $E_8$.

\section*{Code and reproducibility}
The proofs use no numerical certificate. The two limiting calculations take the box limit before varying the finite collection of shifts or primes. All calculations needed for the proof appear in the mathematical argument. For the companion articles, the separate computational supplement is listed in \cite{ZenodoCode}. No program is needed for the present proof.

\section*{Provenance statement}
The exceptional application relies on the individual constructions and specialization theorems cited above. The Dwork and K3 applications combine the indicated companion results and external inputs. 
OpenAI tools assisted with literature searches, mathematical drafting, proof checks and typesetting. This conditional research note is intended for independent review, including verification of the preprint inputs.

\end{document}